\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.15in,textheight=9.05in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,64,106}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The isoperimetric problem for polyhedra with seven and with thirty-two faces},
 pdfauthor={Wren Aquila},pdfsubject={Discrete geometry},
 pdfkeywords={Isoperimetric problem, polyhedra, Lindelof, Goldberg polyhedron, pentagonal prism}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\RR}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\ft}{Fejes T\'oth}
\newcommand{\lin}{Lindel\"of}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Polyhedra with seven and with thirty-two faces]
 {The isoperimetric problem for polyhedra\\ with seven and with thirty-two faces}
\author{Wren Aquila}
\date{December 2026}
\begin{document}
\begin{abstract}
Among convex polyhedra with a given number of faces, which has the
least value of $S^3/V^2$, where $S$ is the surface area and $V$ the
volume? We prove that for at most seven faces the unique minimiser up
to similarity is the right prism with a regular pentagonal base and
height twice the inradius of the base. For at most thirty-two faces
it is the polyhedron with twelve regular pentagonal and twenty
hexagonal faces proposed by Goldberg in 1935. We write the volume of
a polyhedron circumscribed about the unit ball as a signed sum over
a triangulation of the boundary of the convex hull of its contact
points. Each summand satisfies a lower bound in three variables.
Monotonicity and the non-negative length of the corresponding
segment in the polyhedron imply that the two edge terms at each
common side have non-negative sum. For thirty-two faces four such
inequalities and Euler's formula suffice without enumerating
combinatorial types. We verify the inequalities by interval
arithmetic in independent programs.
\end{abstract}
\maketitle
\enlargethispage{3pt}

\section{Introduction}\label{s:intro}

\subsection{The problem}
By a polyhedron we mean a bounded full-dimensional convex polytope
in $\RR^3$, and we count its two-dimensional faces. Write $B^3$ for
the closed unit ball centred at the origin. For a polyhedron $K$ let
$S(K)$ and $V(K)$ denote its surface area and volume. The quotient
$S^3/V^2$ is invariant under similarities. The isoperimetric problem
for polyhedra, which goes back to Lhuilier and Steiner
\cite[\S47]{ft64}, asks for its minimum among polyhedra
with $n$ faces. \lin\ \cite{lin69,lin99} showed that a minimiser
must be circumscribed about a ball touching every face at its
centroid. Steinitz \cite[\S12]{st2} proved existence among
polyhedra with at most $n$ faces and that a minimiser has exactly
$n$ faces. Minkowski's inequality reduces the problem to polyhedra
circumscribed about $B^3$, for which $S=3V$.

Goldberg \cite{gold} stated and L.~\ft\ \cite[Theorem~1]{ft48}
proved that a polyhedron with $n$ faces circumscribed about $B^3$
has volume at least
\begin{equation}\label{e:ft}
 (n-2)\sin 2\omega_n\,(3\tan^2\omega_n-1),\qquad
 \omega_n=\frac{\pi n}{6(n-2)} ,
\end{equation}
with equality exactly for the regular tetrahedron, the cube and
the regular dodecahedron. Goldberg left a convexity assertion
unproved. L.~\ft\ gave a different proof of the bound, and
Florian \cite{fl56} later proved the missing convexity assertion.
See \cite[\S\S43, 47]{ft64}.
For five faces the minimiser is a right prism with equilateral
triangular base and height twice the inradius of the base
\cite{suck,lin99}.
For $n=4,5,6,12$ we have located proofs in the literature.

An abstract of Goldberg \cite{gold31} says that solutions had been
obtained only for $n<8$. In \cite[p.~226]{gold} Goldberg lists the right
pentagonal prism among the determined cases but describes a proof
attributed there to \lin\ as tentative. We have been unable to locate that proof.
In \cite[\S\S13--15]{lin99} \lin\ shows that among circumscribed
prismatic figures with parallel lateral edges, only the regular
prism satisfies the centroid condition. This does not cover every
realisation of the combinatorial type. In \cite[\S21]{lin99} \lin\
also records a gap concerning six faces. Steinitz
\cite[p.~134]{st1} left open whether the regular pentagonal prism
was best even within its type. Berman and Hanes \cite[p.~84]{bh}
remark that for $n=4,\dots,7$ the duals of the polyhedra of maximum
volume with $n$ vertices inscribed in the unit sphere are the
polyhedra with $n$ faces circumscribed about it of minimum volume.
Klee \cite[p.~5]{klee} expressed
uncertainty about seven, and Schoen \cite[p.~160]{schoen}
reported accepted proofs for $4,5,6,12$. Later accounts list
seven as solved \cite[p.~437]{bmp}, \cite[\S5.1]{musin},
\cite[\S1.2]{bl}. The pentagonal prism has thus long been listed as
a solution, but we have been unable to find a proof of its
optimality among all convex polyhedra with seven faces.

For $n=8$ the regular octahedron is not optimal
\cite[\S\S22--23]{lin99}, \cite[p.~134]{st1}. Goldberg \cite[Table~2]{gold} proposed
a type with four quadrilaterals and four pentagons. More generally,
with the exceptions $n=11,13$, Goldberg conjectured
\cite[\S\S8--9]{gold} that a minimiser is \emph{medial}, that is,
simple with every face having $\lfloor6-12/n\rfloor$ or
$\lceil6-12/n\rceil$ sides. Here simple means that three faces
meet at each vertex. For $n=32$ Goldberg's candidate has twelve pentagons
and twenty hexagons, of the combinatorial type of the truncated
icosahedron. Schoen's numerical results \cite[p.~165]{schoen}
support this candidate. See also \cite{lgt} for the problem with
icosahedral symmetry. We are not aware of a previous proof of its
optimality among all polyhedra with at most thirty-two faces.

In concurrent work Korotov \cite[Theorem~1(ii)]{kor} proves the
four-dimensional analogue for $120$ facets: a convex polytope in
$\RR^4$ with at most $120$ facets that contains the unit ball has
volume at least that of the circumscribed regular $120$-cell, with
equality exactly for such $120$-cells.

The first version of this paper was posted on 22 December 2026.
Two later works give independent proofs, one for each face count.
Eriksson \cite[Theorem~1]{eri}, in a record dated 24 December 2026,
proves Theorem~\ref{t:32} with the same constant and the same
equality case. Russell \cite[Theorem~1]{rus}, in a preprint of
27 December 2026, proves Theorem~\ref{t:seven} for polyhedra with
exactly seven faces, again with the same constant and equality
case. Russell also extends the inequality to sets $E\subset\RR^3$
of finite perimeter with $0<|E|<\infty$ whose outer unit normal
takes at most seven values on the reduced boundary apart from a
set of area zero \cite[Corollary~5]{rus}. The convex seven-face
theorem and its equality case are formalised in Lean~4
\cite[\S6]{rus}, in a statement that allows redundant half-spaces
and so covers convex polyhedra with at most seven faces.

\subsection{Results}
\begin{theorem}[Seven faces]\label{t:seven}
Let $K\subset\RR^3$ be a convex polyhedron with at most seven faces.
Then
\[
   \frac{S(K)^3}{V(K)^2}\ \ge\ 270\tan\frac{\pi}{5}
     =270\sqrt{5-2\sqrt5}=196.1664\ldots
\]
Equality holds exactly for right prisms with a regular pentagonal
base and height twice the inradius of the base. Equivalently,
if $K\supseteq B^3$ then $V(K)\ge 10\tan(\pi/5)$, with equality
exactly for such prisms circumscribed about $B^3$.
\end{theorem}

For the second theorem let $L\subset\Sph^2$ be the twelve vertices of
a regular icosahedron and $H$ the twenty centres of its faces,
projected radially to $\Sph^2$. Put
\[
 P_{32}=\{x\in\RR^3:\ \langle x,u\rangle\le1\ \text{for all }u\in L\cup H\}.
\]
It has twelve regular pentagonal faces and twenty hexagonal faces
with sides of two alternating lengths, and it is combinatorially the
truncated icosahedron (Remark~\ref{r:dual}). With
\begin{equation}\label{e:xy}
 x=\frac{3-\sqrt5}{2},\qquad
 b_0=\sqrt{\frac{1+2/\sqrt5}{3}},\qquad
 y=\sqrt{\frac{1-b_0}{1+b_0}} ,
\end{equation}
its volume is
\begin{equation}\label{e:v32}
 V_{32}=\frac{20}{\sqrt3}\,\bigl(6xy-x^2-2y^2\bigr)=4.6244184701\ldots
\end{equation}

\begin{theorem}[Thirty-two faces]\label{t:32}
Let $K\subset\RR^3$ be a convex polyhedron with at most thirty-two
faces. Then
\[
   \frac{S(K)^3}{V(K)^2}\ \ge\ 27\,V_{32}=124.8592\ldots
\]
Equality holds exactly when $K$ is similar to $P_{32}$. Equivalently,
if $K\supseteq B^3$ then $V(K)\ge V_{32}$, with equality exactly when
$K$ is a rotated copy of $P_{32}$.
\end{theorem}

The bound \eqref{e:ft} gives $7.1216\ldots$ for $n=7$ and
$4.6211\ldots$ for $n=32$, so $V_{32}$ exceeds it by a factor of approximately $1+7.0\cdot10^{-4}$. Theorem~\ref{t:32} confirms Goldberg's candidate
for $n=32$.

\subsection{Method}
Let $u_1,\dots,u_n$ be the contact points of a polyhedron $P$
circumscribed about $B^3$. The faces of the convex hull of the $u_i$,
triangulated if necessary, give a triangulation of the sphere, the
Delaunay triangulation of the contact points. Section~\ref{s:dec}
writes $V(P)$ as a sum over its triangles $T$ of a function $\tau(T)$
of the three side lengths. The summands are signed: $\tau$ involves
for each side $e$ of $T$ a signed length $s_{e,T}$, and the two
triangles $T,T'$ on $e$ satisfy
\begin{equation}\label{e:pair}
            s_{e,T}+s_{e,T'}\ \ge\ 0 ,
\end{equation}
because the sum is the length of the corresponding edge of $P$, or
zero for an inserted diagonal.
The angles of the triangles at each $u_i$ add up to $2\pi$.

A lower bound for $\sum_T\tau(T)$ is obtained from inequalities for
single triangles of the form
\begin{equation}\label{e:shape}
 \tau(T)-\sum_{\text{corners }v}\lambda_v\,\alpha_{v,T}
 -\sum_{e\subset T}F_{T,e}\bigl(\theta_e,s_{e,T}\bigr)\ \ge\ c_T ,
\end{equation}
where $\alpha_{v,T}$ are the angles and $\theta_e$ the side lengths of
$T$. The multipliers $\lambda_v$ account for the angle sums. The
functions $F_{T,e}$ are chosen so that
$F_{T,e}(\theta,s)+F_{T',e}(\theta,s')\ge0$ whenever $s+s'\ge0$, so
by \eqref{e:pair} their total over all triangles is non-negative.
Each inequality \eqref{e:shape} concerns one spherical triangle, that
is, three real variables.

The function $\tau$ is bounded on each closed parameter domain
of Section~\ref{s:comp} with fixed cutoff below $\pi/2$.
It is unbounded below if the cutoff is removed. For example,
take the three opposite half gaps on the circumcircle to be
$(\pi/6,2\pi/3,\pi/6)$. Then $\cos R\,\tau$ tends to
$-1/(3\sqrt3)$ as $R$ increases to $\pi/2$.
Even within our cutoffs, dropping the edge terms can spoil a sharp
bound. For the same half gaps, at $R=45^\circ$ with just corner
$0$ of class $\mathrm L$, the expression $P_1$ of \eqref{e:pk}
is about $-0.012$. At $R=74^\circ$ with corner $0$ the apex,
the left side of Proposition~\ref{p:seven}(a) without its edge
terms falls short of $c_0$ by about $0.28$.
The edge terms exploit \eqref{e:pair} to remedy this. They are the
new ingredient of this paper.

Our starting examples have congruent triangles and angle $2\pi/d$
at every corner of degree $d$. Remark~\ref{r:which} describes a
local test in these examples. For seven sites we treat the five
triangulations separately. For thirty-two we adapt the method of
Hoehner \cite[Theorem~1.4, Lemma~7.1 and \S7.2]{hoe}, who proved
that among convex hulls of at most $32$ points on $\Sph^2$ the
inscribed pentakis dodecahedron $\conv(L\cup H)$ has maximum volume.
In that problem the volume of a facial cone is strictly concave
in the spherical half-angles \cite[Lemma~3.18]{hoe}.
The upper bound of \cite{hoe} for one triangle uses slopes indexed by the
degrees $d_i$, deviations of the half-angles from $\pi/d_i$,
and a correction proportional to $\sum_i1/d_i-8/15$.
It is summed there over the facets of a simplicial hull containing the
origin in its interior.

Here we use full angles, two degree classes, the correction
in \eqref{e:pk} and the paired edge terms. Four lower bounds
and Euler's formula suffice (Section~\ref{s:32}). For equality we
adapt the propagation argument of \cite[\S7.3]{hoe} to labelled
triangles. Polarity identifies the two candidate configurations
but does not transfer the volume bound.

Linear programming was used to find the tables. The proofs use
their dyadic node values, the specified constants and the incidence
data, independently of the optimisation (Section~\ref{s:comp}).
Section~\ref{s:eight} reports numerical experiments for eight faces.

\section{Reduction and the triangle decomposition}\label{s:dec}

Throughout, $u_1,\dots,u_n\in\Sph^2$ are distinct points not contained
in a closed hemisphere, $Q=\conv\{u_1,\dots,u_n\}$, so $0\in\inte Q$,
and
\[
   P=P(u_1,\dots,u_n)=\{x\in\RR^3:\ \langle x,u_i\rangle\le1,\ i=1,\dots,n\}.
\]
$P$ is a bounded polyhedron containing $B^3$ with exactly $n$ faces:
the plane $\langle x,u_i\rangle=1$ touches $B^3$ at $u_i$, and
$\langle u_i,u_j\rangle<1$ for $j\ne i$, so a neighbourhood of $u_i$
in this plane lies in $P$. We call $u_i$ the \emph{sites}.

\begin{lemma}[Reduction]\label{l:red}
Let $n\ge4$ and let $v_n$ be the infimum of $V(P(u_1,\dots,u_n))$ over
all configurations of $n$ sites. Let $K$ be a convex polyhedron with
$m\le n$ faces and outer unit normals $w_1,\dots,w_m$.
\begin{enumerate}
\item[(a)] $S(K)^3/V(K)^2\ge 27\,V(P(w_1,\dots,w_m))$, with equality if
and only if $K$ is homothetic to $P(w_1,\dots,w_m)$. If $K\supseteq
B^3$ then $K\supseteq P(w_1,\dots,w_m)$.
\item[(b)] If $m<n$ then $V(P(w_1,\dots,w_m))>V(P(w_1,\dots,w_m,w))$ for
every $w\in\Sph^2$ different from all $w_i$. Hence
$V(P(w_1,\dots,w_m))>v_n$.
\end{enumerate}
Consequently $S(K)^3/V(K)^2\ge27v_n$ for every polyhedron with at
most $n$ faces, and equality holds exactly for the polyhedra
homothetic to some $P(u_1,\dots,u_n)$ of volume $v_n$. If
$K\supseteq B^3$ then $V(K)\ge v_n$, with equality exactly when $K$
is such a $P(u_1,\dots,u_n)$.
\end{lemma}
\begin{proof}
(a) The normals of a bounded polyhedron are not contained in a closed
hemisphere, so $P'=P(w_1,\dots,w_m)$ is bounded. Its support function
satisfies $h_{P'}(w_i)=1$. If $F_i$ is the area of the face of $K$
with normal $w_i$, the mixed volume is
$V(K,K,P')=\frac13\sum_i h_{P'}(w_i)F_i=S(K)/3$. Minkowski's first
inequality $V(K,K,P')^3\ge V(K)^2V(P')$, with equality exactly for
homothetic bodies \cite[Theorem~7.2.1]{schn}, gives the claim. If
$K\supseteq B^3$ then $K=\{x:\langle x,w_i\rangle\le h_i\}$ with
$h_i\ge1$, so $K\supseteq P'$. Since both are convex bodies,
$V(K)=V(P')$ only if $K=P'$. Also $S(P')=3V(P')$ by the unit
heights of its face pyramids.

(b) The point $w$ satisfies $\langle w,w_i\rangle<1$ for all $i$, so
it is an interior point of $P'$. The half-space
$\langle x,w\rangle\le1$ therefore cuts off a set of positive volume.
Repeating this $n-m$ times gives a configuration of $n$ sites with
smaller volume.
\end{proof}

No existence statement and no property of a minimiser is used in
what follows.

\subsection{Spherical triangles}
Let $T$ be a spherical triangle with vertices $a_0,a_1,a_2\in\Sph^2$
that are linearly independent. Its side $e_i$ joins the two vertices
other than $a_i$, has length $\theta_i\in(0,\pi)$, and we put
$t_i=\tan(\theta_i/2)$. The angle at $a_i$ is $\alpha_i$. The plane through
$a_0,a_1,a_2$ does not contain the origin. Let $o$ be its unit normal
pointing away from the origin and define $R\in(0,\pi/2)$ by
$\cos R=\langle a_i,o\rangle$. The vertices lie on the circle of
spherical radius $R$ about $o$. We call $R$ the \emph{circumradius},
$o$ the \emph{circumcentre} and $\{z\in\Sph^2:\langle z,o\rangle>\cos R\}$
the circumscribed cap of $T$. Define
\begin{equation}\label{e:s}
  s_i=\frac{\langle a_j-a_i,\ a_k-a_i\rangle}
           {(1+\langle a_j,a_k\rangle)\,\langle d,a_i\rangle},
  \qquad \{i,j,k\}=\{0,1,2\},
\end{equation}
where $d$ is the unit vector orthogonal to $a_j$ and $a_k$ with
$\langle d,a_i\rangle>0$, and
\begin{equation}\label{e:tau}
  \tau(T)=\frac13\,(t_0s_0+t_1s_1+t_2s_2).
\end{equation}
\begin{lemma}\label{l:s}
$s_i^2=\tan^2R-t_i^2$, and $s_i$ has the sign of the cosine of the
angle at $a_i$ of the planar triangle $a_0a_1a_2$. In particular
$s_i$ and $\tau$ are functions of the three side lengths.
\end{lemma}
\begin{proof}
Put $v=o/\cos R$, so $\langle v,a_l\rangle=1$ for $l=0,1,2$, and $M=(a_j+a_k)/(1+\langle a_j,a_k\rangle)$. Then
$\langle M,a_j\rangle=\langle M,a_k\rangle=1$ and $|M|=\sec(\theta_i/2)$.
The points $z$ with $\langle z,a_j\rangle=\langle z,a_k\rangle=1$
form the line $M+\RR d$, and $v$ lies on it, with $\langle v,a_i\rangle=1$.
Writing $v=M+sd$ and taking the scalar product with $a_i$ gives
$s=(1-\langle M,a_i\rangle)/\langle d,a_i\rangle$, which is
\eqref{e:s} because $1+\langle a_j,a_k\rangle-\langle a_j,a_i\rangle
-\langle a_k,a_i\rangle=\langle a_j-a_i,a_k-a_i\rangle$. Since
$d\perp M$, $s^2=|v|^2-|M|^2=\sec^2R-\sec^2(\theta_i/2)$. The
numerator of \eqref{e:s} is the scalar product of the two sides of
the planar triangle at $a_i$, and the denominator is positive.
\end{proof}

\subsection{The decomposition}
The boundary of $Q$ consists of polygons with vertices among the
sites. Every site is a vertex of $Q$, being an extreme point of the ball.
Triangulate each face of $Q$
that is not a triangle by diagonals. Radial projection gives a
triangulation $G$ of $\Sph^2$ by spherical triangles with vertex set
$\{u_1,\dots,u_n\}$. It has $2n-4$ triangles and $3n-6$ edges, and
the angles of its triangles at each site add up to $2\pi$. The plane
of each face of $Q$ has the origin strictly on its inner side, so
every triangle of $G$ has circumradius $R<\pi/2$ in the sense above,
and the open cap of radius $R$ about its circumcentre contains no
site. We call $G$ a \emph{Delaunay triangulation} of the sites. It is
unique unless four sites lie on an empty circle. For an edge $e$ of
$G$ and a triangle $T$ of $G$ containing it we write $\theta_e$ for
its length and $s_{e,T}$ for the quantity \eqref{e:s} of $T$ belonging
to the side $e$.

\begin{lemma}[Decomposition]\label{l:dec}
Let $G$ be a Delaunay triangulation of the sites $u_1,\dots,u_n$.
\begin{enumerate}
\item[(a)] If $T,T'$ are the two triangles of $G$ on an edge $e$, then
$s_{e,T}+s_{e,T'}\ge0$. It is the length of the segment in which $P$
meets the line $\{z:\langle z,u_i\rangle=\langle z,u_j\rangle=1\}$,
where $e=u_iu_j$. This segment is an edge of $P$, or a single point
when the planar triangles underlying $T$ and $T'$ lie in the same
face of $Q$.
\item[(b)] $V(P)=\sum_{T\in G}\tau(T)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a triangle $T$ of $G$ let $v_T$ be the point $v$ of the proof of
Lemma~\ref{l:s}. If the planar triangle underlying $T$ lies in the face of $Q$ with
supporting plane
$\langle z,o\rangle=\cos R$, then $\langle u_m,o\rangle\le\cos R$ for
all $m$, so $v_T=o/\cos R\in P$.

(a) Let $e=u_iu_j$, let $u_k,u_{k'}$ be the third vertices of $T,T'$,
and let $M$, $d$ be as in Lemma~\ref{l:s} for $T$ and the side $e$.
A spherical triangle lies in the closed hemisphere bounded by the
great circle of each of its sides, and $T,T'$ lie on different sides
of $e$. So the points $u_k$ and $u_{k'}$ lie strictly on opposite
sides of the plane spanned by $u_i,u_j$, hence $\langle d,u_{k'}\rangle<0$ and the
vector belonging to $T'$ is $-d$. Hence $v_T=M+s_{e,T}d$ and
$v_{T'}=M-s_{e,T'}d$. On the line $M+td$ the constraint of $u_k$
reads $t\le s_{e,T}$ and that of $u_{k'}$ reads $t\ge-s_{e,T'}$.
Both $v_T$ and $v_{T'}$ lie in $P$. So $P$ meets the line exactly in
the segment $[v_{T'},v_T]$, of length $s_{e,T}+s_{e,T'}\ge0$. The
face of $P$ in the plane $\langle z,u_i\rangle=1$ and that in the
plane $\langle z,u_j\rangle=1$ meet in this segment. It is a point
exactly when $v_T=v_{T'}$, that is, when $T$ and $T'$ have the same
plane.

(b) The face $F_i$ of $P$ in the plane $\langle z,u_i\rangle=1$ is a
convex polygon with $u_i$ in its relative interior. At a relative interior point $z$ of any side $F_i\cap F_j$ only
these two facet constraints are active, so $z$ exposes
$[u_i,u_j]$ in $Q$. Hence (a) accounts for every side exactly
once in $F_i$. The line containing it is at distance
$|M-u_i|=\tan(\theta_e/2)$ from $u_i$. Therefore the
area of $F_i$ is $\frac12\sum_{e\ni u_i}t_e(s_{e,T}+s_{e,T'})$, where
the edges inside a face of $Q$ contribute zero. $P$ is the union of
the cones with apex $0$ over the $F_i$, of height one, so
\[
 V(P)=\frac13\sum_i\operatorname{area}(F_i)
     =\frac13\sum_{e}t_e\,(s_{e,T}+s_{e,T'})=\sum_{T}\tau(T).\qedhere
\]
\end{proof}

\begin{remark}\label{r:dtau}
Write $A,B,C$ for the angles and $a,b,c$ for the opposite sides.
In the tangent plane at the first vertex take the contact point as
origin. The lines from the other two tangent planes have unit
normals in the two outgoing spherical directions, at angle $A$, and
offsets $t=t_b$ and $u=t_c$. Resolving their intersection along
each line towards the other normal gives
\begin{equation}\label{e:corner}
 s_b=\frac{u-t\cos A}{\sin A},\qquad s_c=\frac{t-u\cos A}{\sin A} .
\end{equation}
Put $K_A=(t s_b+u s_c)/2$. Thus $3\tau=K_A+K_B+K_C$.
Differentiating $K_A=(2tu-(t^2+u^2)\cos A)/(2\sin A)$ gives
$\partial_t K_A=s_b$, $\partial_u K_A=s_c$ and
$\partial_A K_A=(t^2+s_b^2)/2=\tan^2R/2$.
Each side occurs twice and $\dd t_e=(1+t_e^2)\dd\theta_e/2$, so
\begin{equation}\label{e:dtau}
 \dd\tau=\frac{\tan^2R}{6}\,\dd(A+B+C)
        +\frac13\sum_{e}s_e\,(1+t_e^2)\,\dd\theta_e .
\end{equation}
Differentiating $\cos a=(\cos A+\cos B\cos C)/(\sin B\sin C)$
and using its cyclic variants gives
\begin{equation}\label{e:da}
 \dd a=\frac{\sin A}{\sin a\,\sin B\,\sin C}\,
        \bigl(\dd A+\cos c\,\dd B+\cos b\,\dd C\bigr)
\end{equation}
and the two cyclic formulas. Together these give the partial
derivatives of $\tau$ with respect to the angles in closed form.
\end{remark}

\section{Certificates}\label{s:cert}

A function $g\colon\RR\to\RR$ is \emph{odd and non-decreasing} if
$g(-s)=-g(s)$ and $g(s)\le g(s')$ for $s\le s'$. Then
$g(s)+g(s')\ge g(s)+g(-s)=0$ whenever $s+s'\ge0$. More generally we
call a pair of functions $(g,g')$ \emph{admissible} if
$g(s)+g'(s')\ge0$ whenever $s+s'\ge0$. If $h$ is non-decreasing, the
pair $\bigl(h(s),-h(-s')\bigr)$ is admissible.

\begin{lemma}[Certificate principle]\label{l:cert}
Let $G$ be a Delaunay triangulation of the sites $u_1,\dots,u_n$, and
let $\rho<\pi/2$ be at least the circumradius of each of its
triangles. Suppose given real numbers $\lambda_v$ for the vertices,
real numbers $c_T$ for the triangles, and for every triangle $T$ and
every side $e$ of $T$ a function $F_{T,e}\colon(0,\pi)\times\RR\to\RR$,
such that for the two triangles $T,T'$ on an edge $e$ the pair
$\bigl(F_{T,e}(\theta,\cdot),F_{T',e}(\theta,\cdot)\bigr)$ is
admissible for every $\theta$. Suppose that for every triangle $T$ of
$G$, with vertices $v_0,v_1,v_2$ and opposite sides $e_0,e_1,e_2$,
the inequality
\begin{equation}\label{e:star}
 \tau(T^*)-\sum_{i=0}^2\lambda_{v_i}\alpha_i(T^*)
        -\sum_{i=0}^2F_{T,e_i}\bigl(\theta_i(T^*),s_i(T^*)\bigr)\ \ge\ c_T
\end{equation}
holds for every spherical triangle $T^*$ with circumradius at most
$\rho$ and labelled corners $0,1,2$. Then
\[
   V(P)\ \ge\ \sum_{T}c_T+2\pi\sum_v\lambda_v .
\]
If equality holds, then equality holds in \eqref{e:star} for
$T^*=T$, for every triangle $T$ of $G$.
\end{lemma}
\begin{proof}
Apply \eqref{e:star} to $T^*=T$ and sum over the triangles of $G$.
The terms $\tau(T)$ add up to $V(P)$ by Lemma~\ref{l:dec}(b). The
angle terms add up to $2\pi\sum_v\lambda_v$. For each edge the two
terms $F_{T,e}(\theta_e,s_{e,T})+F_{T',e}(\theta_e,s_{e,T'})$ are
non-negative by admissibility and Lemma~\ref{l:dec}(a).
The difference in the conclusion is the sum of these edge sums
and all individual triangle slacks. Equality forces each to vanish.
\end{proof}

\section{A bound for the circumradius}\label{s:cap}

\begin{lemma}[Cap lemma]\label{l:cap}
Let $0<\rho<\pi/2$ and suppose that some triangle of a Delaunay
triangulation of the sites $u_1,\dots,u_n$ has circumradius at least
$\rho$. Then
\begin{equation}\label{e:cap}
 V(P)\ \ge\ b_n(\rho):=\frac{\pi}{3}\Bigl[\frac{\sin^2\rho}{\cos\rho}
   +n\Bigl(\Bigl(1-\frac{1+\cos\rho}{n}\Bigr)^{-2}-1\Bigr)\Bigr].
\end{equation}
\end{lemma}
\begin{proof}
For $z\in\Sph^2$ let $D(z)$ be the spherical distance from $z$ to the
nearest site. The ray from the origin through $z$ leaves $P$ at
distance $\sec D(z)$, and $D<\pi/2$ since $P$ is bounded. Hence
$3V(P)=\int_{\Sph^2}\sec^3D\dd\sigma$. Let $p$ be the circumcentre of
the triangle in question. Its circumscribed cap contains no site and
has radius at least $\rho$, so the open cap of radius $\rho$ about $p$
contains no site. Hence $D(z)\ge\rho-r$ for a point $z$ at distance
$r\le\rho$ from $p$. The cap contributes at least
\[
 2\pi\int_0^\rho\sec^3(\rho-r)\sin r\dd r=\pi\,\frac{\sin^2\rho}{\cos\rho}.
\]
The complement of the cap has area $2\pi(1+\cos\rho)$. Divide it into
$n$ measurable pieces according to the nearest site. The piece $A_i$
of $u_i$ lies in the open hemisphere about $u_i$, and on it the
integrand is $\sec^3$ of the distance to $u_i$, which increases with
the distance. Among subsets of that hemisphere of the same area
$a_i$, the integral is least for the disc about $u_i$, where it
equals $M(a_i)=\pi\bigl[(1-a_i/2\pi)^{-2}-1\bigr]$. The function $M$
is convex on $[0,2\pi)$, so $\sum_iM(a_i)\ge nM\bigl(2\pi(1+\cos\rho)/n\bigr)$.
\end{proof}

We use Lemma~\ref{l:cap} only through two numerical facts:
\begin{equation}\label{e:capnum}
\begin{aligned}
  b_7(74.7^\circ)&=7.2784\ldots>10\tan\frac{\pi}{5}=7.2654\ldots,\\
  b_{32}(45.1^\circ)&=4.62457\ldots>V_{32}=4.62441\ldots
\end{aligned}
\end{equation}
So a configuration of seven sites with $V(P)\le10\tan(\pi/5)$ has all
Delaunay circumradii below $74.7^\circ$, and one of thirty-two sites
with $V(P)\le V_{32}$ has all of them below $45.1^\circ$.

\begin{remark}\label{r:cap2}
The verification of Proposition~\ref{p:four} up to $45.1^\circ$
covers more than is needed. For $n=32$ suppose
some circumradius is at least
$\rho_0=\arccos(5/6)=33.557\ldots^\circ$. Put
$w=\arccos(15/16)$ and $z=\rho_0-w$. The concentric cap of radius
$z$ lies in the empty cap, so its contribution to $3V(P)$ is at
least
\[
 2\pi\int_0^z\sec^3(\rho_0-r)\sin r\dd r
   =\pi\cos\rho_0\,(\tan\rho_0-\tan w)^2 .
\]
Use the disc estimate on the complement of area $2\pi(1+\cos z)$.
Since $\cos z=(75+\sqrt{341})/96$, we obtain
\[
 V(P)\ge\frac{\pi}{3}\left[
 \frac{65-3\sqrt{341}}{135}
 +32\left(\left(\frac{3072}{2901-\sqrt{341}}\right)^2-1\right)
 \right]>4.62445>V_{32},
\]
using $\pi>3.14159$ and $18.46618<\sqrt{341}<18.46619$. So a
configuration with $V(P)\le V_{32}$ has all circumradii below
$\rho_0$.
\end{remark}

\section{Thirty-two faces}\label{s:32}

\subsection{The triangle \texorpdfstring{$T_0$}{T0} and the constants}
Let $T_0$ be the spherical triangle with angles $(2\pi/5,\pi/3,\pi/3)$.
By the cosine rule for angles its sides are $a$ with $\cos a=\sqrt5/3$,
opposite the angle $2\pi/5$, and $b=c$ with $\cos b=b_0$. In the
notation \eqref{e:xy}, $\tan(a/2)=x$ and $\tan(b/2)=y$, and
\eqref{e:corner} at a corner of angle $\pi/3$ gives
\[
 s_a=\frac{2y-x}{\sqrt3},\qquad s_b=s_c=\frac{2x-y}{\sqrt3},\qquad
 m^*:=\tau(T_0)=\frac{xs_a+2ys_b}{3}=\frac{V_{32}}{60}.
\]
Near $T_0$ regard $\tau$ as a function of the three angles $(A,B,C)$
and put
\[
 \lambda_5:=\frac{\partial\tau}{\partial A}(T_0),\qquad
 \lambda_6:=\frac{\partial\tau}{\partial B}(T_0)=\frac{\partial\tau}{\partial C}(T_0).
\]
At $T_0$, \eqref{e:da} reads
$\dd a=2\sin\frac{2\pi}{5}\,(\dd A+b_0\dd B+b_0\dd C)$ and
$\dd b=\sqrt3\,(\dd B+\frac{\sqrt5}{3}\dd C+b_0\dd A)$, and
$\tan^2R=x^2+s_a^2$. By \eqref{e:dtau}, with $U=2\sin(2\pi/5)(1+x^2)s_a$,
$W=\sqrt3\,(1+y^2)s_b$ and $J=(x^2+s_a^2)/6$,
\begin{equation}\label{e:lam}
\begin{aligned}
 \lambda_5&=J+\frac{U+2b_0W}{3}=0.4040041578\ldots,\\
 \lambda_6&=J+\frac{b_0U+(1+\sqrt5/3)W}{3}=0.4033071994\ldots
\end{aligned}
\end{equation}
Finally let
\[
   \kappa=0.4226414624437597 .
\]
We distinguish two classes of labels, $\mathrm L$ and $\mathrm H$, and
put $\lambda_{\mathrm L}=\lambda_5$, $\vartheta_{\mathrm L}=2\pi/5$,
$\lambda_{\mathrm H}=\lambda_6$, $\vartheta_{\mathrm H}=\pi/3$. For a
spherical triangle $T$ whose corners $0,1,2$ carry classes
$\gamma_0,\gamma_1,\gamma_2$, exactly $k$ of them equal to $\mathrm L$, let
\begin{equation}\label{e:pk}
 P_k(T)=\tau(T)-\sum_{i=0}^2\lambda_{\gamma_i}\bigl(\alpha_i-\vartheta_{\gamma_i}\bigr)
        -m^*-\frac{\kappa\,(k-1)}{5}.
\end{equation}
The side $i$, opposite corner $i$, receives the class $X_i\in
\{\mathrm{LL},\mathrm{LH},\mathrm{HH}\}$ given by the classes of its two
endpoints. By the definition of the constants, $P_1(T_0)=0$ when the
corner of $T_0$ with angle $2\pi/5$ carries the class $\mathrm L$, and
the gradient of $P_1$ vanishes there.

\begin{proposition}[Four inequalities, computer-assisted]\label{p:four}
There are three functions $G_{\mathrm{LL}}$, $G_{\mathrm{LH}}$,
$G_{\mathrm{HH}}$ from $[0,\pi)\times\RR$ to $\RR$, each odd and
non-decreasing in the second variable for every value of the first,
such that for $k=0,1,2,3$ and
every spherical triangle $T$ with circumradius at most $45.1^\circ$
and classes on its corners, exactly $k$ of them $\mathrm L$,
\begin{equation}\label{e:four}
  \Phi_k(T):=P_k(T)-\sum_{i=0}^2G_{X_i}\bigl(\theta_i,s_i\bigr)\ \ge\ 0 .
\end{equation}
Equality holds exactly when $k=1$ and $T$ is congruent to $T_0$ with
the class $\mathrm L$ at the corner of angle $2\pi/5$. Moreover
\begin{equation}\label{e:window}
   \frac{\pi\lambda_6}{3}=0.42234\ldots\ <\ \kappa\ <\ \frac{\pi\lambda_5}{3}=0.42307\ldots
\end{equation}
\end{proposition}
The functions are specified, and the proof is described, in
Section~\ref{s:comp}.

\subsection{The count}
\begin{lemma}\label{l:count}
Let $G$ be a Delaunay triangulation of $32$ sites all of whose
triangles have circumradius at most $45.1^\circ$. Give a site the
class $\mathrm L$ if its degree $d_v$ in $G$ is at most $5$ and the
class $\mathrm H$ otherwise, and let
$X=\sum_{v\in\mathrm L}(5-d_v)\ge0$ and
$Y=\sum_{v\in\mathrm H}(d_v-6)\ge0$. Then
\begin{equation}\label{e:count}
 V(P)-V_{32}\ \ge\ \sum_{T\in G}\Phi_{k(T)}(T)
   +\frac{2\pi\lambda_5-6\kappa}{5}\,X+\Bigl(\kappa-\frac{\pi\lambda_6}{3}\Bigr)Y ,
\end{equation}
where $k(T)$ is the number of corners of $T$ of class $\mathrm L$.
Both coefficients are positive.
\end{lemma}
\begin{proof}
$G$ has $60$ triangles, and $\sum_Tk(T)=D_{\mathrm L}$, the sum of
the degrees of the sites of class $\mathrm L$. Let $n_{\mathrm L}$ be
their number. Euler's formula gives $\sum_v(6-d_v)=12$, that is,
$n_{\mathrm L}+X-Y=12$, so
$D_{\mathrm L}=5n_{\mathrm L}-X=60+5Y-6X$. The angles at each site
add up to $2\pi$, hence
\[
 \sum_T\sum_{i}\lambda_{\gamma_i}(\alpha_i-\vartheta_{\gamma_i})
 =\sum_v\lambda_{\gamma(v)}\bigl(2\pi-d_v\vartheta_{\gamma(v)}\bigr)
 =\frac{2\pi\lambda_5}{5}X-\frac{\pi\lambda_6}{3}Y .
\]
With Lemma~\ref{l:dec}(b) and \eqref{e:pk},
\[
 V(P)=\sum_T\tau(T)=\sum_TP_{k(T)}(T)+60m^*+\frac{\kappa}{5}(5Y-6X)
      +\frac{2\pi\lambda_5}{5}X-\frac{\pi\lambda_6}{3}Y .
\]
Both triangles on an edge $e$ assign to it the same class, so they
use the same function $G_{X}(\theta_e,\cdot)$, and
$G_X(\theta_e,s_{e,T})+G_X(\theta_e,s_{e,T'})\ge0$ by
Lemma~\ref{l:dec}(a). Hence
$\sum_TP_{k(T)}(T)\ge\sum_T\Phi_{k(T)}(T)$. The coefficients are
positive by \eqref{e:window}.
\end{proof}
Vertices of degree $3$, $4$ or at least $7$ need no separate
treatment: they contribute to $X$ or $Y$. The bound on the
circumradii is needed only to apply Proposition~\ref{p:four}.

\subsection{The extremal configuration}
\begin{lemma}\label{l:att}
The convex hull of $L\cup H$ has $60$ triangular faces. Their radial
projections are congruent to $T_0$, with the angle $2\pi/5$ at the
point of $L$. In particular $V(P_{32})=60\,m^*=V_{32}$.
\end{lemma}
\begin{proof}
Let $\delta=1/\sqrt5$ be the scalar product of adjacent vertices of
the icosahedron. Non-adjacent distinct vertices have scalar product
$-\delta$ or $-1$. For $p\in L$ and $h\in H$, with $h$ the normalised sum
of the vertices $p_1,p_2,p_3$ of a face, $\langle p,h\rangle
=\sum_i\langle p,p_i\rangle/\sqrt{3+6\delta}\le b_0$, with equality
exactly if $p$ is a vertex of that face. Let $p,q$ be adjacent
vertices and $h,h'$ the two faces containing both. Put
$\eta=(1-b_0)/(b_0-\delta)=2/(1+3b_0)\in(0,1)$ and
$f(z)=\langle z,p+\eta q\rangle$. On $H$ the maximum of $f$ is
$(1+\eta)b_0$, attained only at $h$ and $h'$. Further
$f(p)=1+\eta\delta=(1+\eta)b_0$, and $f\le\delta+\eta<1+\eta\delta$ on
$L\setminus\{p\}$. So $p,h,h'$ span a face of the hull. The $60$
ordered pairs $(p,q)$ give $60$ distinct triangular faces, and a
polytope with $32$ vertices has at most $60$ faces. The rotation
group of the icosahedron permutes these triangles transitively, and
each of them is mapped to itself by the reflection in the plane
through $0$, $p$ and $q$, which exchanges $h$ and $h'$. There are five
of them around each point of $L$ and six around each point of $H$, so
their angles are $2\pi/5$ at $p$ and $\pi/3$ at $h$ and $h'$.
\end{proof}
\begin{remark}\label{r:dual}
In the polar polyhedron $P_{32}$ the vertex indexed by $(p,q)$ is
joined to the one indexed by $(q,p)$ and to the two indexed by
$(p,r)$ with $r$ next to $q$ around $p$. These are exactly the
adjacencies of the truncated icosahedron. The face at $p$ is a
regular pentagon by fivefold symmetry. Around each $h$ the
neighbours alternate between $H$ and $L$. By Lemma~\ref{l:dec}(a)
the hexagon has alternating side lengths $2s_a$ and $2s_b$,
distinct since $x\ne y$. Finally $\conv(L\cup H)$ and its polar
body are centrally symmetric, so an orthogonal image under a map
$U$ of determinant $-1$ is also the image under the rotation $-U$.
\end{remark}

\begin{lemma}\label{l:rigid}
Let $G$ be a triangulation of $\Sph^2$ by spherical triangles with
vertices of classes $\mathrm L$ and $\mathrm H$ such that every
triangle is congruent to $T_0$, with exactly one vertex of class
$\mathrm L$, at its angle $2\pi/5$. Then the vertex set is the image
of $L\cup H$ under an orthogonal map.
\end{lemma}
\begin{proof}
Let $G_0$ be the triangulation of Lemma~\ref{l:att}. Apply an
orthogonal map that carries one triangle $T$ of $G$ to a triangle of
$G_0$, respecting classes. Let $T'$ be the triangle of $G$ across a
side $e$ of $T$. If $e$ joins two vertices of class $\mathrm H$, the
third vertex of $T'$ has class $\mathrm L$. Otherwise it has
class $\mathrm H$. In both cases its distances from the two endpoints of
$e$ are prescribed by $T_0$, which leaves two points, mirror images
in the plane spanned by $e$, and it lies on the side opposite to $T$.
The same holds in $G_0$. So $T'$ is a triangle of $G_0$. The triangles
of $G$ are connected through common sides, hence all of them belong to
$G_0$, and since both triangulations cover the sphere they coincide.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{t:32}}{2}}
By Lemma~\ref{l:red} it suffices to show that $V(P)\ge V_{32}$ for
every configuration of $32$ sites, with equality only for images of
$L\cup H$ under orthogonal maps, which are also images under
rotations by Remark~\ref{r:dual}. Lemma~\ref{l:att} shows that
equality holds for these. Let $u_1,\dots,u_{32}$ be sites with
$V(P)\le V_{32}$, and let $G$ be a Delaunay triangulation. By
Lemma~\ref{l:cap} and \eqref{e:capnum} all circumradii are below
$45.1^\circ$. By Lemma~\ref{l:count} and
Proposition~\ref{p:four}, $V(P)-V_{32}\ge0$. Hence $V(P)=V_{32}$,
so $X=Y=0$ and $\Phi_{k(T)}(T)=0$ for every triangle. By the equality
statement of Proposition~\ref{p:four}, every triangle has exactly one
corner of class $\mathrm L$ and is congruent to $T_0$ with that
corner at the angle $2\pi/5$. Lemma~\ref{l:rigid} completes the
proof. \qed

\section{Seven faces}\label{s:seven}

A triangulation of $\Sph^2$ with seven vertices is one of five
combinatorial types, with degree sequences
\[
 4^55^2,\qquad 3\,4^35^3,\qquad 3^24^25^26,\qquad 3^24^36^2,\qquad 3^35^36 .
\]
To see this, delete a vertex of degree three and fill its link
by a triangle. For more than four vertices this triangle cannot
already be a face, since that would close a tetrahedral sphere.
Call the inverse move stacking. On five vertices the degree sum
forces a vertex of degree three, so the result is the face-transitive
triangular bipyramid. On six vertices minimum degree four gives
the octahedron, since the missing edges form a perfect matching
and all eight possible triangles must occur. Otherwise we stack
on the triangular bipyramid. Equivalently, start with a tetrahedron
$uvwx$ and stack $y,z$ on $uvw,uvx$, respectively. The symmetries
$(u\,v)$ and $(w\,x)(y\,z)$ act transitively within each of the
three face types of degrees $345,355,445$. Stacking on the
octahedron or on these types in order gives the last four
sequences displayed above.

On seven vertices with minimum degree four, a vertex of maximum
degree has degree five or six by the degree sum $30$. The disc
complementary to its open star has at most one interior vertex.
Any chord of the boundary cuts off on at least one side a polygon
with no interior vertex. A smallest such polygon over all chords
is a triangle, since a further diagonal would cut off a smaller
one. Its middle boundary vertex has degree three on the sphere,
a contradiction. With no chords, the hexagon with no interior
vertex is impossible and the pentagon with one interior vertex
must be a fan. This gives the first type, the pentagonal bipyramid.

In the realisation coming from the right regular pentagonal prism
circumscribed about $B^3$, the two apexes of degree $5$ are
antipodal and the five other sites are equally spaced on their
equator. The ten triangles are congruent to the triangle $T'_0$
with sides $(2\pi/5,\pi/2,\pi/2)$ and angles
$(2\pi/5,\pi/2,\pi/2)$, for which $\tau(T'_0)=\tan(\pi/5)$. Let
\[
 \lambda_{\mathrm P}=3-\sqrt5,\qquad
 \lambda_{\mathrm E}=\frac{5-\sqrt5}{3},\qquad
 c_0=\sqrt{5-2\sqrt5}-\frac{\pi\,(43-11\sqrt5)}{15}.
\]
The first two are the partial derivatives of $\tau$ with respect to
the angles at $T_0'$, at the apex and at the other two corners.
Indeed put $t=\tan(\pi/5)$, so $t^2=5-2\sqrt5$. At $T'_0$ the
half-tangents are $(t,1,1)$ and the offsets are $(1,t,t)$ by
\eqref{e:corner}, so $\tan^2R=1+t^2$. Here \eqref{e:da} reads
$\dd a=\dd A$ and
$\dd b=(\dd B+\cos\frac{2\pi}{5}\dd C)/\sin\frac{2\pi}{5}$, and
$t\,(1+\cos\frac{2\pi}{5})=\sin\frac{2\pi}{5}$. By \eqref{e:dtau}
the derivatives with respect to the three angles are
\[
 \left(\frac{1+t^2}{2},\ \frac{5+t^2}{6},\ \frac{5+t^2}{6}\right)
  =(\lambda_{\mathrm P},\lambda_{\mathrm E},\lambda_{\mathrm E}).
\]
Also $c_0=t-\frac{2\pi}{5}\lambda_{\mathrm P}-\pi\lambda_{\mathrm E}$,
so $10c_0+2\pi(5\lambda_{\mathrm E}+2\lambda_{\mathrm P})=10t$.

\begin{proposition}[Seven faces, computer-assisted]\label{p:seven}
\begin{enumerate}
\item[(a)] There are two functions $G_{\mathrm E}$, $G_{\mathrm P}$
from $[0,\pi)\times\RR$ to $\RR$, odd and non-decreasing in the
second variable, such that every spherical triangle $T$ with circumradius at
most $74.7^\circ$ and labelled corners $0,1,2$ satisfies
\[
 \tau(T)-\lambda_{\mathrm P}\alpha_0-\lambda_{\mathrm E}(\alpha_1+\alpha_2)
 -G_{\mathrm E}(\theta_0,s_0)-G_{\mathrm P}(\theta_1,s_1)-G_{\mathrm P}(\theta_2,s_2)\ \ge\ c_0,
\]
with equality exactly when $T$ is congruent to $T_0'$ with corner $0$
at the angle $2\pi/5$.
\item[(b)] For each of the other four combinatorial types $G$
there are numbers $\lambda_v,c_T$ and functions $F_{T,e}$ as in
Lemma~\ref{l:cert}, admissible in pairs on every edge for every
$\theta\in(0,\pi)$, such that \eqref{e:star} holds strictly for
each face $T$ of $G$ and every labelled spherical triangle $T^*$
of circumradius at most $74.7^\circ$. The quantity
$\sum_T c_T+2\pi\sum_v\lambda_v$ is at least $7.2899$, $7.7348$,
$8.0202$ and $7.6880$ for the types $3\,4^35^3$, $3^24^25^26$,
$3^24^36^2$ and $3^35^36$, respectively.
\end{enumerate}
\end{proposition}

\subsection*{Proof of Theorem~\texorpdfstring{\ref{t:seven}}{1}}
By Lemma~\ref{l:red} it suffices to consider seven sites.
The prism just described has base area $5\tan(\pi/5)$ and
height $2$, so $V=10\tan(\pi/5)=7.2654\ldots$.
Let $u_1,\dots,u_7$ be sites with $V(P)\le10\tan(\pi/5)$
and $G$ a Delaunay triangulation. By
Lemma~\ref{l:cap} and \eqref{e:capnum} all circumradii are below
$74.7^\circ$. If $G$ is not the bipyramid,
Proposition~\ref{p:seven}(b) and Lemma~\ref{l:cert} give
$V(P)\ge7.2899>10\tan(\pi/5)$, a contradiction. So $G$ is the
bipyramid. Apply Lemma~\ref{l:cert} with $\lambda_{\mathrm P}$ at
the two apexes, $\lambda_{\mathrm E}$ at the other five vertices,
$c_T=c_0$, the function $G_{\mathrm E}$ on the five edges joining
vertices of degree $4$ and $G_{\mathrm P}$ on the ten edges at the
apexes. This gives
$V(P)\ge10c_0+2\pi(5\lambda_{\mathrm E}+2\lambda_{\mathrm P})
=10\tan(\pi/5)$. If equality holds, every triangle is congruent to
$T_0'$ with the apex at the angle $2\pi/5$. All five equatorial
sites are perpendicular to both apexes. If the apex vectors were
independent their common perpendicular space would meet $\Sph^2$
in only two points. Thus the distinct apexes are antipodal.
Consecutive sites on their equator are separated by $2\pi/5$,
as seen from either apex. These are precisely the contact points
of the stated prism. \qed

\section{The computer-assisted part}\label{s:comp}

\subsection{What is proved}
The computational inputs are Propositions~\ref{p:four}
and~\ref{p:seven} and the strict comparisons in \eqref{e:capnum}
and \eqref{e:window}. The ancillary files contain the data and the
verification programs. We use zero-based indices.

\emph{Thirty-two faces.} In \texttt{cert32\_C.json} the arrays are
in \texttt{nodes}, with key \texttt{HL} for $\mathrm{LH}$.
The knots and $\kappa$ are exact decimal fractions. The fields
\texttt{mstar}, \texttt{lam5} and \texttt{lam6} are approximations
only. We use the exact value $m^*$ and the exact derivatives
$\lambda_5,\lambda_6$ defined in Section~\ref{s:32}.
The functions $G_X$, $X\in\{\mathrm{LL},\mathrm{LH},\mathrm{HH}\}$,
are given by integer arrays $N^X_{ij}$, $0\le i\le45$,
$0\le j\le35$, on the grid of knots
\[
\begin{aligned}
 (\vartheta_i)&=(0,\,0.06,\,\dots,\,0.42,\ 0.45,\,0.47,\,\dots,\,0.99,\ 1,\,1.06,\,\dots,\,1.54),\\
 (\sigma_j)&=(0,\,0.02,\,\dots,\,0.5,\ 0.55,\,\dots,\,1).
\end{aligned}
\]
Let $B_X$ interpolate $2^{-30}N^X_{ij}$ bilinearly on this grid. Put
\[
 G_X(\theta,s)=\operatorname{sign}(s)\,
 B_X\bigl(\min(\theta,1.54),\min(|s|,1)\bigr).
\]
Integer comparisons give $N^X_{i0}=0$ and
$N^X_{ij}\le N^X_{i,j+1}$. Linear interpolation in $\theta$ takes
convex combinations of non-decreasing rows, so clipping and odd
extension give functions that are odd and non-decreasing in $s$.
For the labelled $T_0$ the edge terms of $\Phi_1$ are
$G_{\mathrm{HH}}(a,s_a)$ and twice $G_{\mathrm{LH}}(b,s_b)$. Each
vanishes throughout a neighbourhood of its argument.
For $R\le45.1^\circ$ we have $\theta\le2R<1.5743$ and
$|s|\le\tan R\le\tan(45.1^\circ)<1.0035$.
Both upper clips are needed on this domain.

\emph{Seven faces.} In \texttt{bip\_cert.json} the arrays
\texttt{GE\_numerators} and \texttt{GP\_numerators} give
$G_{\mathrm E},G_{\mathrm P}$ on $(i/10,j/10)$,
$0\le i\le27$, $0\le j\le37$, with odd extension in $s$ and
clipping to the grid.
All seven-face table entries are the stored integers divided by
$2^{20}$.

The files \texttt{exact\_g1.json} through \texttt{exact\_g4.json}
are in the order of Proposition~\ref{p:seven}(b). Use
$\lambda_v=\texttt{lam\_num}[v]/2^{60}$ and
$c_T=\texttt{c\_num}[t]/2^{60}$ for triangle number $t$.
Corner $i$ is vertex \texttt{triangles}[$t$][$i$].
The record \texttt{terms}[$t$][$i$] specifies the key of a table
$H$ in \texttt{tables} and a sign $\epsilon$ for the opposite side.
Take the node integers from \texttt{numerators} and put
\[
 F_{T,e_i}(\theta,s)=\epsilon H(\theta,\epsilon s).
\]
The grid is $(i/5,j/5)$ with $0\le i\le14$ and $-19\le j\le19$.
For a general table read column $j+19$. For an odd table read
column $j$ for $j\ge0$ and extend oddly. In every case clip to
the grid and interpolate bilinearly. The bounds
$\theta\le2R<2.7$ and $|s|\le\tan(74.7^\circ)<3.7$
keep the arguments in range. We check monotonicity on integer rows
and the zero column at $s=0$ for odd tables. The two records at an
edge use the same table, with opposite signs for a general table
and two plus signs for an odd one. This proves admissibility.

\subsection{How it is proved}
Up to orthogonal maps a labelled triangle is determined by $R$
and the central angles $\psi_i$ of the three arcs on its
circumcircle. Arc $i$ joins the other two vertices and avoids
vertex $i$. Thus $\psi_i>0$, $\sum_i\psi_i=2\pi$, and
$h_i=\psi_i/2$ is the planar chord angle at vertex $i$.
With indices modulo three and $\operatorname{atan2}$ taking
values in $[0,\pi]$ here, we have
\[
\begin{gathered}
 \sin\frac{\theta_i}{2}=\sin R\,\sin h_i,\qquad
 s_i=\frac{\tan R\,\cos h_i}{\cos(\theta_i/2)},\qquad
 \tau=\frac{\sin^2R}{3\cos R}\sum_{i}\frac{\sin h_i\cos h_i}{1-\sin^2R\,\sin^2h_i},\\
 \alpha_i=\pi-\varphi_{i+1}-\varphi_{i+2},\qquad
 \varphi_i=\operatorname{atan2}\bigl(\cos R\,\sin h_i,\ \cos h_i\bigr).
\end{gathered}
\]
The first formula follows from the chord length and the second
from Lemma~\ref{l:s}, including the sign of $\cos h_i$.
For the angles put the circumcentre at the north pole.
In the tangent basis pointing east and north at vertex $i$,
the directions to the next and previous vertices are proportional
to $(\cos h_j,\cos R\sin h_j)$ and
$(-\cos h_k,\cos R\sin h_k)$, respectively, where $2h_j,2h_k$
are the corresponding gaps. This follows by projecting the two
chords on the basis. The function $\varphi(h)$ is increasing and
$\varphi(\pi-h)=\pi-\varphi(h)$. Since $h_j+h_k<\pi$, the included
angle is $\pi-\varphi_j-\varphi_k$, also for a gap exceeding $\pi$.

The closed parameter domain is $0\le R\le\rho$, $h_i\ge0$,
$\sum_i h_i=\pi$. These formulas extend continuously in the
parameters, since $\cos(\theta_i/2)\ge\cos R>0$.
The first program covers it by the map
\[
 (h_0,h_1,h_2)=\pi(u,(1-u)v,(1-u)(1-v)),\qquad 0\le u,v\le1 .
\]
This is onto, by taking $u=h_0/\pi$ and, if $u<1$,
$v=h_1/(\pi-h_0)$. For \eqref{e:four} we order the classes as
$\mathrm{HHH},\mathrm{LHH},\mathrm{HLL},\mathrm{LLL}$ for
$k=0,1,2,3$. Relabelling covers every ordering, and interchanging
corners 1 and 2 preserves each slack, so $v\le1/2$ suffices here.
The second program uses $(R,h_0/\pi,h_1/\pi)$ on the product of
an interval and a triangle.

We enclose the slack (left side minus right side) on each cell
by outward-rounded interval arithmetic. We use direct evaluation
and a mean value bound. For a point $p$ in the cell $C$, a slack
$f$ and interval bounds $D_j$ on its partial derivatives, we use
\[
 f(z)\in f(p)+\sum_j D_j(z_j-p_j),\qquad z\in C .
\]
For a table we enclose the slopes of the pieces traversed, including
zero in a clipped direction. This suffices even at knots. Along a
segment in $C$ the arguments are analytic, so each knot level is
met finitely often or the corresponding argument is constant there.
On a grid line either adjacent formula gives the same tangential
derivative. Integrating along the segment proves the inclusion.
A fixed derivative sign permits restriction to the minimising face
of a box. On a polyhedral cell the lower endpoint of the affine
interval bound is concave in $z$, so it suffices to check its
vertices.

Cells beyond the radius cutoff are discarded. Every other final
cell has a strictly positive lower bound on the part under
consideration or is contained in a local box $N$ proved separately.
All remaining cells are subdivided until these tests succeed.

There are two local arguments, for $\Phi_1$ at $T_0$ and for the
slack in Proposition~\ref{p:seven}(a) at $T'_0$.
In each case corner $0$ has angle $2\pi/5$. By symmetry and the
positive offsets the labelled point is given by
\[
 R=\arctan\sqrt{t_0^2+s_0^2},\quad
 h_0=\arcsin\frac{\sin(\theta_0/2)}{\sin R},\quad
 h_1=h_2=(\pi-h_0)/2 .
\]
Each computation encloses this point in the interior of its $N$
and checks that the table entries used throughout $N$ vanish.
The smooth slack has value and gradient zero by the exact
identities in Sections~\ref{s:32} and~\ref{s:seven} and the chain
rule. On every subbox of a partition of $N$, interval arithmetic shows
that every matrix in the enclosure of its Hessian is positive definite.
Taylor's formula on the segment from the labelled point to any
other point of $N$ gives strict positivity there.
The comparisons in \eqref{e:capnum} and \eqref{e:window}
are verified by intervals.

\subsection{Independent programs}\label{ss:two}
Two independently written programs verified the four inequalities
\eqref{e:four} and the $41$ inequalities of
Proposition~\ref{p:seven}, including the local checks. They share
the certificate data. A third verified \eqref{e:four} and
\eqref{e:window}.

The first uses binary64 intervals with outward rounding and series
bounds for elementary functions. It assumes correctly rounded
binary64 basic operations and square roots. Its initial boxes in
$(R,u,v)$ cover $[0,51/64]\times[0,1]\times[0,1/2]$ for thirty-two
faces and $[0,21/16]\times[0,1]^2$ for seven. The counts of final
boxes over the respective inequalities are
\[
\begin{array}{c|rrrr}
 n&\text{positive bound}&\text{inside }N&\text{beyond cutoff}&\text{total}\\
 32&9{,}882{,}244&1{,}144&6{,}769&9{,}890{,}157\\
 7&16{,}501{,}737&580&104{,}655&16{,}606{,}972
\end{array}
\]
For seven faces it uses the rational grids above. For thirty-two
faces it takes the nearest binary64 numbers as knots, including
the last knot for clipping. Its enclosure of $\kappa$ includes
the exact decimal.
The counts are those of its first complete runs. The copy in the
ancillary files includes later revisions, which are listed there.

A separate integer interval program checked the exact tilings of
all $45$ initial domains and the exclusions. It repeated the
positive lower bound tests for all $312{,}588$ such boxes for the
bipyramid, for samples of $3{,}000$ per triangle in the four other
seven-vertex types and for at least $10{,}000$ per inequality
in \eqref{e:four}. It also repeated the local check for $T_0$ and
the counting and cap comparisons for thirty-two faces.

The second program uses Arb ball arithmetic \cite{arb}, the exact
decimal knots and $\kappa$, and its own subdivisions and local boxes.
For thirty-two faces through $45.1^\circ$ it proved positive
bounds on $2{,}892{,}965$ cells and placed $1{,}116$ in $N$.
For seven faces through $74.7^\circ$ the corresponding counts
were $9{,}865{,}747$ and $444$. There were no unresolved cells.
It also checked admissibility, the list of triangulations, the
four totals in Proposition~\ref{p:seven}(b), \eqref{e:capnum}
and \eqref{e:window}. As a consistency check it compared numerical
enclosures of \eqref{e:lam} with those from differentiation.
For thirty-two faces it also verified all four inequalities with
the knots and $\kappa$ rounded to binary64, and repeated both
versions on the smaller domain of Remark~\ref{r:cap2}.

The third program was written independently of the other two,
from the statements and the data files. It uses its own binary64
interval arithmetic with directed rounding and its own series
bounds, the exact decimal knots and $\kappa$, its own coordinates
and its own local box. For thirty-two faces through
$45.1^\circ$ it proved $\Phi_0,\Phi_2,\Phi_3>4.9\cdot10^{-6}$ and
$\Phi_1>10^{-9}$ outside its local box, on $767{,}095$ final cells,
with $760$ further cells inside the local box and none unresolved.

The first verification also implies the assertion for the exact
decimal grid. Dividing adjacent differences of the node values
by the corresponding decimal knot spacings gives absolute slopes
less than $1/25$ in each direction, hence the same bounds inside
every cell. In each coordinate map the rounded knots to the
decimal ones by linear interpolation between consecutive knots.
The rounded-grid interpolant equals the decimal-grid interpolant
at the mapped arguments. After clipping, the changes from the
decimal-grid arguments are at most $2^{-53}$ in $\theta$ and
$2^{-54}$ in $|s|$, by the rounding bounds at the knots and
linearity between them. This holds also between two versions of
the last knot, by constant extension. The change in the slack is
at most $3(2^{-53}+2^{-54})/25<3\cdot10^{-17}$.
Every positive box bound in the first verification of
\eqref{e:four} exceeds $2.6\cdot10^{-15}$.
For the remaining boxes the first program's $N$ lies in
\[
 (.3959,.3962)\times(.3758,.3761)\times(.4998,.5002)
\]
in the coordinates $(R,u,v)$.
Substitution in the formulas of the preceding subsection puts
$(\theta,s)$ in $(.72,.74)\times(.16,.18)$ for $\mathrm{HH}$
and in $(.64,.66)\times(.24,.26)$ for both $\mathrm{LH}$ sides.
The $\mathrm{HH}$ nodes through $(.75,.22)$ in both coordinates
and the $\mathrm{LH}$ nodes through $\theta=.73$ at all offsets
are zero. Thus on $N$ the slack is unchanged.

As a numerical check we tested the decomposition and the
thirty-two-face summation on configurations including cocircular
sites and vertices of degrees ranging from $3$ to $12$.

\section{Remarks}\label{s:eight}

\begin{remark}[Which face numbers]\label{r:which}
At a triangle where \eqref{e:star} is sharp its left side has
a minimum. A useful test when the edge terms vanish locally
is to set $\lambda_i=\partial_{\alpha_i}\tau$ at that triangle
and examine the Hessian of $\tau-\sum_i\lambda_i\alpha_i$.
Consider congruent triangles with angles $2\pi/d_i$, where $d_i$
are the degrees at the three vertices. Examples include the
bipyramids dual to right regular $(n-2)$-gonal prisms with $n$
faces. In the inscribed problem concavity makes each such
configuration optimal among the inscribed realisations of its
triangulation containing the origin \cite[Remark~3.20]{hoe}. In addition to the regular cases we tested the degree triples
$(3,4,4)$, $(5,4,4)$, $(6,4,4)$, $(7,4,4)$, $(8,4,4)$, $(3,6,6)$,
$(4,6,6)$, $(5,6,6)$, $(4,6,8)$ and $(4,6,10)$. Numerically, the
Hessian was positive definite for $(5,4,4)$ and $(5,6,6)$, and
appeared indefinite or singular for the other triples on this
list. The test alone does not decide whether a certificate exists.
\end{remark}

\begin{remark}[Eight faces, numerical observations]\label{r:eight}
We have no proof of optimality for eight faces. For polyhedra
circumscribed about $B^3$ the smallest volume we found numerically
was $V\simeq6.7009171036$, with $27V\simeq180.92476$.
The candidate has symmetry $D_{2d}$ and four isosceles trapezoids
and four pentagons, of the type proposed by Goldberg
\cite[Table~2]{gold}.\footnote{Table~2 of \cite{gold} (p.~234)
gives $180.23$ as the value of $S^3/V^2$ in the row for this type.
The inclinations to the axis printed in the same row, $53^\circ07'$
and $15^\circ23'$, correspond to $t_1=36^\circ53'$ and
$t_2=105^\circ23'$ in the notation of this remark and give
$S^3/V^2=27V\simeq180.925$.} Its eight outward unit normals are given
approximately by
\[
 (\pm\sin t_j,0,\cos t_j),\quad(0,\pm\sin t_j,-\cos t_j),
 \qquad j=1,2,
\]
where $t_1\simeq36.813757^\circ$ and $t_2\simeq105.251799^\circ$.
Its Delaunay triangles have two shapes. We did not find a sharp
certificate of the form \eqref{e:star}. In one experiment with
each side length sampled within $0.15$ radians of its candidate
value, the linear program gave about $6.69265$, a shortfall of
about $0.0083$. This sampled value provides no certified lower
bound for the continuous problem. We also found a numerical saddle
at volume $6.7151962\ldots$, about $0.21\%$ higher. At this
non-simple configuration the numerical Hessian for each of the two
choices of diagonal had one negative eigenvalue.
\end{remark}

\begin{remark}[A constant-volume family]
For $0\le s\le1/3$ put $c=\sqrt{1-s^2}$. Take as unit normals
$\pm e_3$ and
\[
 (c\cos(k\pi/3),c\sin(k\pi/3),(-1)^k s),\qquad 0\le k<6 .
\]
The section at height $z$, $|z|\le1$, is the intersection
of two oppositely oriented concentric equilateral triangles of
inradii $r_\pm=(1\pm sz)/c$. Neither radius exceeds twice the
other. Cutting from the first triangle three corners of altitude
$2r_+-r_-$ gives section area
\[
 3\sqrt3\,r_+^2-\sqrt3(2r_+-r_-)^2
 =\sqrt3(2-6s^2z^2)/c^2 .
\]
Integration from $-1$ to $1$ gives $4\sqrt3$ throughout.
At $s=0$ we have a regular hexagonal prism. For $0<s<1/3$ there
are two hexagons and six quadrilaterals. At $s=1/3$ the north
pole and the three side normals of negative height have pairwise
scalar product $-1/3$. Together with their antipodes these are the
vertices of a cube on the sphere, giving a regular octahedron.
This explains the equal volumes of the regular octahedron and the
regular hexagonal prism noted by \lin\ \cite[\S22]{lin99}.
\end{remark}

\begin{remark}[Five and six faces]
For six faces \eqref{e:ft} is sharp. For five faces there is
no analogue of Proposition~\ref{p:seven}(a) with odd non-decreasing
edge functions giving the sharp prism total, even locally.
At the triangular bipyramid triangle the angles are
$(2\pi/3,\pi/2,\pi/2)$ and the offsets are $(1,\sqrt3,\sqrt3)$.
All offsets stay positive nearby. Dropping the subtracted edge
functions therefore preserves any lower bound there. For a sharp
total the constant must equal the value of the resulting smooth
expression at the stated triangle, since all six triangles have
these labelled angles. Stationarity forces multipliers
$(2,4/3,4/3)$ by Remark~\ref{r:dtau}.

Now vary the angles as $(2\pi/3-2t,\pi/2+3t,\pi/2+3t)$.
To compute the expansion, the formulas in Section~\ref{s:comp}
give $\varphi_i=\pi/2+\alpha_i-\tfrac12\sum_j\alpha_j$,
$\cot h_i=\cos R\cot\varphi_i$, and
$(t_i,s_i)=\tan R\,(\sin\varphi_i,\cos\varphi_i)$.
Since $\sum_{i<j}\cot h_i\cot h_j=1$, we get
\[
 6\tau=\Bigl(\sum_{i<j}\cot\varphi_i\cot\varphi_j-1\Bigr)
          \sum_i\sin(2\varphi_i).
\]
Substituting $(\pi/3-4t,\pi/6+t,\pi/6+t)$ for the $\varphi_i$
gives $\tau=\sqrt3+4t+(128/3)t^3+O(t^4)$.
The angle terms remove the linear term, so small negative $t$
contradicts the lower bound.
\end{remark}

\end{document}